\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,graphicx,needspace}
\usepackage[section]{placeins}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Symplectic Isotopy in All Degrees and the Siebert–Tian Conjecture},pdfauthor={Qiyuan Gu}}
\usepackage[figure]{hypcap}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\Crefname{theorem}{Theorem}{Theorems}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{section}{Section}{Sections}
\Crefname{figure}{Figure}{Figures}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\Pone}{\PP^1}
\newcommand{\F}{\mathbb F}
\newcommand{\field}{\mathbf F_2}
\newcommand{\M}{\mathcal M}
\newcommand{\cO}{\mathcal O}
\newcommand{\cK}{\mathcal K}
\newcommand{\Sinfty}{S_\infty}
\newcommand{\Xo}{X^\circ}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Pic}{Pic}

\title{Symplectic Isotopy in All Degrees\\and the Siebert--Tian Conjecture}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Every closed embedded symplectic surface in the complex projective plane is symplectically isotopic to a nonsingular algebraic curve of the same degree. We prove a general isotopy theorem for symplectic four-manifolds by counting curves through points separately in each isotopy class. A bounded lift of the Abel--Jacobi map on intersection divisors determines the parity of the count. On rational ruled surfaces the theorem applies in all degrees over the base. A relative version for the complement of a negative section allows us to treat disconnected branch surfaces. We deduce the Siebert--Tian conjecture for positive hyperelliptic Lefschetz fibrations of genus $g\geq2$ over the sphere with distinct critical values and irreducible singular fibers. For each such genus we also construct two fibrations with two-node fibers, one holomorphic and one nonholomorphic, which become isomorphic on separating the critical values.
\end{abstract}

\section{Introduction}

Two nonsingular plane curves of the same degree are isotopic through complex curves, since their pencil has only finitely many singular members. For a closed connected symplectic surface in $\PP^2$ the degree still determines the genus by adjunction. Does it also determine the embedding up to symplectic isotopy? This is the symplectic isotopy problem~\cite[Question~1.1]{GS}.

\begin{theorem}\label{thm:plane}
Let $\ell$ be the line class in $\PP^2$ with the Fubini--Study form. For every integer $d\geq1$, each closed embedded symplectic surface representing $d\ell$ is symplectically isotopic to every nonsingular algebraic curve of degree $d$.
\end{theorem}

Gromov treated lines and conics, using uniqueness through five general points for conics~\cite[p.~338]{Gro}. Sikorav proved the result for cubics~\cite[Theorem~3]{Sik}, Shevchishin through degree six~\cite[Theorem~1]{She}, and Siebert and Tian through degree seventeen~\cite[Theorem~C]{ST}. The degree bound in the latter proof enters in deforming limits with multiple components. Their lectures~\cite{STLect} survey this approach. In his work on braid monodromy of cubics, Datta announced a proof in all degrees in a sequel listed as in preparation~\cite[p.~6 and reference~4]{Dat}.

By \Cref{thm:plane} and symplectic isotopy extension~\cite[Proposition~0.3]{ST}, the Hamiltonian diffeomorphism group of $\PP^2$ acts transitively on these surfaces in each degree. Starkston's criterion~\cite[Theorem~1.2]{Sta} gives $\binom d2$ disjoint embedded Lagrangian disks with boundary on the surface and interiors disjoint from it. Cutting along their boundary circles gives $d$ surfaces of genus zero, each pair joined along one circle.

Moishezon constructed infinite families of singular symplectic plane curves with the same degree and the same numbers of nodes and cusps, no two of them smoothly isotopic~\cite[Theorem~1.1]{ADK}. In higher dimensions Auroux proved symplectic isotopy for the zero sets of uniformly transverse asymptotically holomorphic sections of a vector bundle twisted by sufficiently high powers of a prequantum line bundle~\cite[Corollary~2]{AurAH}.

Gromov also considered curves of degree $d$ through $n=d(d+3)/2$ points~\cite[p.~338]{Gro}. A unique algebraic curve of degree $d$ passes through $n$ general points. Even if the total count stays odd as the almost complex structure varies, a second isotopy class could contribute an even number of curves. We compute the parity separately in each class.

For an arbitrary symplectic surface $C$ of degree $d$ and genus $h$, we choose an almost complex structure making $C$ holomorphic and choose $n$ distinct points on $C$. The curve $C$ contributes one. Any other solution has $d^2$ intersections with $C$, counted with multiplicity, and
\[
                  d^2-n=\frac{(d-1)(d-2)}{2}-1=h-1.
\]
In genus zero there can be no other solution. In positive genus the $h-1$ remaining intersections lead to an incidence problem on the symmetric product of $C$.

The argument applies to an arbitrary closed symplectic four-manifold with vanishing first Betti number. We call the class of an embedded symplectic sphere of square $-1$ an \emph{exceptional class}.

\begin{theorem}\label{thm:isotopy}
Let $(X,\omega)$ be a closed connected symplectic four-manifold with $b_1(X)=0$. Suppose $A\in H_2(X;\Z)$ satisfies
\[
 A^2>0,\qquad c_1(TX,\omega)\cdot A>0,\qquad
 A\cdot E\geq 0\quad\text{for every exceptional class } E.
\]
Any two connected closed embedded symplectic surfaces in class $A$ are symplectically isotopic. If $X$ has no exceptional classes and both surfaces are disjoint from a fixed embedded symplectic sphere $\Sinfty$ of negative square, the isotopy can be taken in $X\setminus\Sinfty$.
\end{theorem}

In $\PP^2$ each component of a symplectic surface has positive degree by area, so two components would have positive intersection. The surface is therefore connected. Since $(d\ell)^2=d^2$, $c_1\cdot d\ell=3d$ and the plane has no exceptional classes, \Cref{thm:isotopy} implies \Cref{thm:plane}.

\begin{corollary}\label[corollary]{cor:ruled}
On a symplectic $S^2$-bundle over $S^2$, every connected closed embedded symplectic surface is symplectically isotopic to a holomorphic curve for some complex structure on the bundle.
\end{corollary}

Siebert and Tian proved \Cref{cor:ruled} through degree seven over the base~\cite[Theorem~B]{ST}. Their motivation was the classification of Lefschetz fibrations. A hyperelliptic curve of genus $g$ is a double cover of a sphere branched at $2g+2$ points. For a hyperelliptic Lefschetz fibration with irreducible singular fibers these points trace out a smooth surface in a sphere bundle~\cite[Theorem~1.2]{STcover}. Its degree over the base is six in genus two and exceeds seven in every higher genus.

We use the convention of Siebert and Tian~\cite[Introduction]{STcover}. A positive Lefschetz fibration $p\colon M\to S^2$ on a closed oriented four-manifold has connected regular fiber $\Sigma_g$ and finitely many critical points in distinct fibers, with local model $(z,w)\mapsto zw$ in orientation-preserving coordinates. We indicate explicitly when we allow several critical points in a fiber. A singular fiber is irreducible if its normalization is connected. An isomorphism consists of orientation-preserving diffeomorphisms of the total spaces and of the bases intertwining the maps.

For $g\geq2$ we fix a double cover $\Sigma_g\to S^2$ branched at a set $S$ of $2g+2$ points. The fibration is hyperelliptic if, for some marking of a regular fiber, the monodromy lies in the centralizer of the covering involution in $\Mod(\Sigma_g)$. Descent to the quotient sphere gives a permutation action on $S$, or equivalently on the Weierstrass points. Transitivity below refers to this action.

\begin{theorem}[Siebert--Tian conjecture]\label{thm:hol}
Every positive hyperelliptic Lefschetz fibration $p\colon M\to S^2$ of genus $g\geq 2$ with distinct critical values and only irreducible singular fibers is isomorphic to a holomorphic fibration. It admits a model as a double cover of a Hirzebruch surface branched over a smooth algebraic curve, followed by the ruling. If the action on the Weierstrass points is transitive, the ruled surface can be taken to be $\F_0$ or $\F_1$.
\end{theorem}

Siebert and Tian proposed this statement in~\cite[Remark~2.2]{STcover} and proved the genus-two theorem under a transitivity hypothesis~\cite[Theorem~A]{ST}. Their preprint~\cite[Theorem~A]{STpre} uses transitivity on the branch points, while the published statement requires generation of the mapping class group. The conjecture is the case without reducible fibers of their more general question about the proportion of reducible fibers~\cite[Conjecture~5.2]{STLect}. Auroux explained its relevance to fiber sums in higher genus~\cite[final remark]{AurFS}.

In the nontransitive case with singular fibers, one component of the branch surface is a section of square $-e$ for some positive even $e$~\cite[Proposition~2.3]{STcover}. Its negative real index $2(1-e)$ obstructs the use of generic almost complex structures~\cite[p.~962]{ST}. We keep the section holomorphic and apply the relative assertion of \Cref{thm:isotopy} to the other component. When the section occurs with multiplicity $s$ in a limit, the expected number of point conditions on the remaining class drops by $s+\binom{s}{2}e$ by~\eqref{eq:fixed}.

If two nodes occur in one fiber, separating them changes the classification even when one keeps track of the permutation monodromy.

\begin{theorem}\label{thm:pair}
For every $g\geq 2$ there are two positive hyperelliptic Lefschetz fibrations of genus $g$ over $S^2$ on the same oriented four-manifold with the same transitive permutation monodromy on the Weierstrass points. All their singular fibers are irreducible, four with one node and $4g$ with two nodes. One fibration is holomorphic and the other is not isomorphic to any holomorphic fibration. Arbitrarily small separations of the critical values can be chosen so that the resulting fibrations are isomorphic.
\end{theorem}

The proof of \Cref{thm:isotopy} uses two cobordisms. The first, in \Cref{sec:count}, makes the count in each isotopy class independent of the almost complex structure and point conditions. In \Cref{sec:div} we choose a holomorphic normal bundle $L$ of $C$ and points on $C$ at which no nonzero section of $L$ vanishes simultaneously. Another curve in the same homology class can cut out a divisor on $C$ outside the linear system $|L|$. For the second cobordism we deform all these divisors into $|L|$, where none contains the prescribed points.

In \Cref{sec:lift} we construct this deformation by intersecting a three-chain between homologous curves with $C$. The result is a relative one-cycle on $C$ whose boundary is the difference of the intersection divisors. Since $H_3(X;\Z)=0$, its relative class is independent of the bounding chain. Its periods lift the Abel--Jacobi images to the universal cover of the Jacobian and stay bounded even when the curves degenerate. We contract this cover to a point and lift the contraction to the family of linear systems. Thus the other solutions occur in even numbers in each class, and the class of $C$ is distinguished by its odd count.

For \Cref{thm:hol} we must also control the projection of the branch surface. In \Cref{sec:ruling,sec:hol} we move the ruling with the surface and use normal deformations to separate its branch values. The two fibrations of \Cref{thm:pair} differ by a full twist in a sphere with marked points. In \Cref{sec:twist,sec:obstruction} we show that a holomorphic model would force a symmetry of the branch curve whose action on integral homology is incompatible with the twist.

\section{Counting curves in a symplectic isotopy class}\label{sec:count}

We work under the hypotheses of \Cref{thm:isotopy}, writing $\Sinfty=\varnothing$ in the absolute case and $\Sinfty^2=-e$ in the relative case. Isotopies take place in $\Xo=X\setminus\Sinfty$, whereas limits of curves are taken in $X$. We use $\omega$-compatible almost complex structures $J$ with a prescribed restriction to $TX|_{\Sinfty}$ preserving $T\Sinfty$.

Suppose $A$ has a connected embedded symplectic representative in $\Xo$. With $c_1=c_1(TX,\omega)$ we write $h$ for its genus and $n$ for the number of point conditions, so that
\begin{equation}\label{eq:invariants}
 m=A^2,\qquad 2h-2=m-c_1\cdot A,\qquad n=m+1-h=c_1\cdot A+h-1.
\end{equation}
For a simple curve of class $D$ and domain genus $k$ the real Fredholm index modulo reparametrization is $2\lambda(D,k)$, where
\[
 \lambda(D,k)=c_1\cdot D+k-1,\qquad
 \nu(D)=\tfrac12(D^2+c_1\cdot D).
\]
By adjunction $\lambda(D,k)\leq\nu(D)$, with equality precisely for an embedding~\cite[Proposition~2.5]{McD}. In particular $\lambda(A,h)=\nu(A)=n$.

For an ordered tuple $\mathbf q=(q_1,\ldots,q_n)$ of distinct points of $\Xo$ and a symplectic isotopy class $\cK$ of connected representatives of $A$ in $\Xo$, let $N_{\cK}(J,\mathbf q)$ count modulo two the embedded $J$-holomorphic curves in $\cK$ through $\mathbf q$ when this set is finite. We first show that the count cannot change by degeneration to a curve with several components.

A connected $J$-holomorphic cycle in class $A$ is a sum
\begin{equation}\label{eq:cycle}
 Z=s\Sinfty+\sum_i r_i B_i,\qquad [Z]=A,
\end{equation}
with connected support. The $B_i$ are distinct images of simple maps from closed connected domains, each image meeting $\Xo$. The $r_i$ are positive integers and $s$ is a nonnegative integer, zero if the sphere is absent. Write $A_i=[B_i]$ and $\lambda_i=\lambda(A_i,h_i)$, with $h_i$ the genus of the simple domain. The number of point conditions a component can carry depends on the simple image alone.

\begin{lemma}\label[lemma]{lem:index}
If every $\lambda_i\geq0$, then $\sum_i\lambda_i\leq n-1$ unless $Z$ is a single embedded curve of multiplicity one.
\end{lemma}

\begin{proof}
The calculation in the proof of~\cite[Lemma~2.7]{McD} uses genericity only to ensure $\lambda_i\geq0$. It gives $\nu(r_i A_i)\geq\lambda_i$ when $A_i^2\geq0$, with equality only for a multiplicity-one embedding or a multiple of an embedded torus of square zero. A negative-square image must be an exceptional sphere and has $\lambda_i=0$.

Let $R$ be the class of the sum of the nonnegative-square terms. By positivity of intersections~\cite[Theorem~2.123]{Wen},
\[
 \sum_i\lambda_i\leq\sum_{A_i^2\geq0}\nu(r_i A_i)\leq\nu(R).
\]
If $R=A$, equality throughout requires the distinct images to be disjoint. Connectedness then leaves a single image, and $A^2>0$ excludes a multiple torus of square zero.

In the absolute case the remaining terms have classes $r_jE_j$ for exceptional classes $E_j$. If there is at least one such term, then
\[
 2\bigl(\nu(A)-\nu(R)\bigr)
 = (A-R)\cdot(A+R)+c_1\cdot(A-R)
 = \sum_j r_j(1+A\cdot E_j+R\cdot E_j)>0.
\]
Here $A\cdot E_j\geq0$ by hypothesis and $R\cdot E_j\geq0$ by positivity. In the relative case there are no exceptional classes, so $R=A-s[\Sinfty]$. Since $A\cdot\Sinfty=0$ and $c_1\cdot\Sinfty=2-e$,
\begin{equation}\label{eq:fixed}
 \nu(A)-\nu(R)=s+\binom{s}{2}e .
\end{equation}
Thus $\sum_i\lambda_i\leq n-s$ without any regularity assumption on $\Sinfty$.
\end{proof}

\begin{proposition}\label[proposition]{prop:parity}
Suppose that every connected $J$-holomorphic cycle in class $A$ through $\mathbf q$ is a regular multiplicity-one embedding, with marked evaluation transverse to $\mathbf q$. There are then finitely many solutions. For each $\cK$ the count $N_{\cK}(J,\mathbf q)$ is independent of the pair satisfying these conditions.
\end{proposition}

\begin{proof}
Consider a sequence of embedded curves in class $A$ for almost complex structures converging in $C^\infty$. Gromov compactness applied without markings gives a stable limit after passage to a subsequence~\cite[Definition~1.6 and Theorem~1.1]{IS}. Factoring its nonconstant maps through simple curves~\cite[Theorem~2.120]{Wen} and adding the covering degrees over each image gives a cycle~\eqref{eq:cycle}. Hausdorff convergence to its support preserves the incidence conditions for converging tuples.

We will also use the homology of this convergence. For any open neighborhood $W$ of $\supp Z$, the curves $B^{(j)}$ in the subsequence satisfy
\begin{equation}\label{eq:localclass}
       [B^{(j)}]=[Z]\quad\text{in }H_2(W;\Z)\quad\text{for all sufficiently large }j .
\end{equation}
Indeed, on a common smooth domain the maps converge uniformly to the limiting map composed with a collapse of circles to nodes. The collapse sends the fundamental class to the sum of the component classes, and short geodesics give a homotopy in $W$.

If $Z$ is a multiplicity-one embedding, it is disjoint from $\Sinfty$ by positivity in the relative case. It already accounts for the full genus $h$. The remaining components would be trees of constant spheres, impossible by stability at a leaf. Convergence is then smooth up to reparametrization. Small normal graphs are symplectically isotopic to the limit in $\Xo$ by scaling the graph.

At the specified pair the constrained moduli space is thus compact. Each embedding has unique markings over $\mathbf q$, and the constrained linearization on a local slice is an isomorphism. There are finitely many solutions, each of which continues uniquely for nearby data. Compactness excludes any other nearby solutions. We can therefore perturb both endpoint structures to generic ones without changing any of the counts.

For later use we state the localized form of transversality. Varying $J$ only on an open set $V\subset\Xo$ suffices for regularity of simple curves meeting $V$ and transversality of marked evaluation to each prescribed subtuple of $\mathbf q$~\cite[Theorems~4.8, 4.48 and 4.60]{Wen}. Indeed, each such curve has an injective point in $V$ even if all the markings lie outside $V$. Imposing $j$ points gives real dimension $2(\lambda_i-j)$. With $V=\Xo$ at the perturbed ends, every $B_i$ thus has $\lambda_i\geq0$ and carries at most $\lambda_i$ prescribed points.

The compatible structures with our restriction along $\Sinfty$ form a connected space, by interpolation of metrics and polar decomposition. For a generic path $J_t$ joining the perturbed ends, the parametrized simple moduli spaces for curves meeting $\Xo$ with $j$ marks are regular of dimension $2\lambda_i+2j+1$~\cite[Theorem~4.12 and Remark~4.15]{Wen}. We join the point tuples in the ordered configuration space of $\Xo$, which is connected. Evaluation can be made transverse to each moving subtuple in the interior by perturbing the path of points. Flows of finitely many vector fields supported in $\Xo$ and spanning $TX$ along the paths suffice. Their times can be chosen independently at the different marks and multiplied by $t(1-t)$ to fix the endpoints. Parametric transversality applies simultaneously to the countably many classes, genera and subtuples.

The dimension after imposing $j$ moving points is $2(\lambda_i-j)+1$, still negative when $j>\lambda_i$. Thus every component other than $\Sinfty$ carries at most $\lambda_i$ points throughout the path, and $\Sinfty$ carries none. By \Cref{lem:index} only multiplicity-one embeddings can occur in a limit through all $n$ points. The constrained family is a compact one-manifold with boundary the two endpoint sets. The isotopy class is locally constant on it, so its boundary has even cardinality in each class.
\end{proof}

\section{Intersection divisors on a fixed surface}\label{sec:div}

Fix a connected embedded symplectic representative $C$ of $A$ in $\Xo$. We shall choose $J$ making $C$ holomorphic and impose all $n$ point conditions on $C$. For this choice we will prove the formula
\begin{equation}\label{eq:parity}
 N_{\cK}(J,\mathbf q)=
 \begin{cases}
  1 & \text{if } C\in\cK,\\
  0 & \text{otherwise.}
 \end{cases}
\end{equation}
There are two uses for the holomorphic normal bundle of $C$. Its sections describe all solutions close to $C$, and their zero divisors give a linear system into which we will deform the intersection divisors of the other curves.

Give $C$ a complex structure inducing its orientation and the normal bundle $L$ a holomorphic structure. Since $\deg L=m>2h-2$, Serre duality and Riemann--Roch give $H^1(C,L)=0$ and $h^0(C,L)=n$. We can choose distinct points $q_1,\ldots,q_n$ of $C$ for which
\begin{equation}\label{eq:ev}
 H^0(C,L)\longrightarrow\bigoplus_{j=1}^n L_{q_j}
\end{equation}
is an isomorphism. At each step a point outside the zeros of a nonzero section in the remaining space lowers the dimension by one. For $Q=\sum_j q_j$ this gives $H^0(C,L(-Q))=0$.

A neighborhood of $C$ can be identified symplectically with a neighborhood of the zero section in $L$ with the K\"ahler form
\[
 \pi^*(\omega|_C)+\mathrm i\,\partial\bar\partial\|w\|^2 ,
\]
where $\pi$ denotes projection and $w$ the fiber vector. Indeed, in symplectically orthogonal normal coordinates a choice of Hermitian metric makes the forms agree along $C$ as bilinear forms, so relative Moser applies~\cite[Theorem~7.4]{CdS}. We fix an open disk bundle $U$ with closure in this neighborhood in $\Xo$. Extending metrics and taking polar decompositions gives compatible structures on $X$ agreeing with the model on $\overline U$ and with the prescribed structure along $\Sinfty$. We vary $J$ on $V=\Xo\setminus\overline U$ to obtain transversality for every subtuple of $\mathbf q$ as in the proof of \Cref{prop:parity}.

\begin{lemma}\label[lemma]{lem:tube}
The pair $(J,\mathbf q)$ satisfies the hypotheses of \Cref{prop:parity}. Among the solutions only $C$ lies in $\overline U$.
\end{lemma}

\begin{proof}
A closed nonconstant curve in $\overline U$ projects holomorphically to $C$ with positive degree, since a fiber disk contains no such curve. Its area equals this degree times $\omega(A)$ by retraction onto $C$. If it occurs in a cycle of class $A$, it accounts for the entire cycle and projects with degree one. It is therefore the graph of a holomorphic section of $L$. The only such graph through $\mathbf q$ is $C$ by~\eqref{eq:ev}. At $C$ the normal operator $\bar\partial_L$ is onto. Moving the marks supplies the tangent directions at the $q_j$ and~\eqref{eq:ev} supplies the normal directions.

In every other cycle through $\mathbf q$ each $B_i$ of~\eqref{eq:cycle} meets $V$ and contains at most $\lambda_i$ of the points. By \Cref{lem:index} a connected such cycle is a multiplicity-one embedding, regular and transverse by our choice of $J$.
\end{proof}

For a fixed class $\cK$ let $\M$ denote the space of embedded $J$-holomorphic curves in $\cK$ meeting $V$. The conditions on the isotopy class and on meeting $V$ are open, so $\M$ is a smooth manifold of real dimension $2n$ without boundary. To prove~\eqref{eq:parity} it remains to show that an even number of curves in $\M$ pass through $\mathbf q$.

Each simple image $B\ne C$ determines an effective divisor $I(B)$ on $C$. At each preimage of $C$ on the smooth domain we count the vanishing order of a local holomorphic defining function of $C$ and place this multiplicity at the image point. The intersections are isolated by unique continuation, and their local degrees give $\deg I(B)=[B]\cdot A$. We extend $I$ additively to cycles without component $C$, with $I(\Sinfty)=0$ in the relative case.

For $B\in\M$ the degree is $m=n+h-1$ by~\eqref{eq:invariants}. If $h=0$, this proves~\eqref{eq:parity} since $m<n$. For the remainder of the divisor argument suppose $h\geq1$. The condition that $B$ contain $\mathbf q$ now reads
\begin{equation}\label{eq:inc}
 I(B)\in\Lambda=Q+\Sym^{h-1}C\ \subset\ Y=\Sym^m C .
\end{equation}
Here $\Sym^0 C$ is a point. Near any divisor the coefficients of the monic polynomials with the given roots in disjoint coordinate disks give holomorphic coordinates on $Y$~\cite[\S3]{DS}.

Adding $Q$ multiplies these polynomials by fixed factors. Thus $\Lambda$ is a closed complex submanifold of codimension $n$, including at repeated roots. By~\eqref{eq:ev},
\begin{equation}\label{eq:miss}
                  \Lambda\cap |L|=\varnothing .
\end{equation}

\begin{lemma}\label[lemma]{lem:div}
The intersection divisor varies smoothly on each simple moduli space of curves meeting $V$. On $\M$ the divisor map $I$ is transverse to the incidence submanifold $\Lambda$ of~\eqref{eq:inc}.
\end{lemma}

\begin{proof}
For smooth local representatives $u_s$ on a fixed differentiable domain~\cite[\S4.3]{Wen}, take disjoint closed disks around the preimages of $C$ under $u_0$ with boundaries missing the intersections. Each disk $\Delta$ maps into a holomorphic chart $(z,w)$ with $C=\{w=0\}$. For small $s$ all intersections still lie in the interiors of the disks. With $z_s=z\circ u_s$ and $w_s=w\circ u_s$, the power sums of the points contributed by $\Delta$ are
\[
 \frac{1}{2\pi\mathrm i}\int_{\partial\Delta} z_s^{\,k}\frac{dw_s}{w_s},
 \qquad k\geq1 .
\]
The residue theorem applies for each complex structure on the domain. The integrals along the fixed boundary are smooth in $s$, hence so are the coefficients by Newton's identities.

Near an embedding through $q_j$ we choose the coordinates centered at $q_j$ so that $z$ is a coordinate on both curves. Nearby embeddings have equations $w=f_s(z)$. On a small disk $f_s=P_s h_s$ for the monic intersection polynomial $P_s$ and a holomorphic unit $h_s$ depending smoothly on $s$ by Cauchy's formula applied to $f_s/P_s$ on the boundary. Incidence is the vanishing of the constant term of $P_s$, even at a multiple root (\Cref{fig:inc}). At a solution,
\[
             d_s P_s(0)=h_s(0)^{-1}\,d_s f_s(0).
\]
These differentials are normal evaluations up to invertible factors. Transversality of marked evaluation to $\mathbf q$ implies their simultaneous surjectivity, since the marks account for precisely the tangent directions.
\end{proof}

\begin{figure}[!htbp]
\centering
\includegraphics[width=.84\linewidth]{figures/incidence.pdf}
\caption{For $w=z^2+az+b$ the two intersections with $w=0$ coalesce as $b$ passes through zero with $a=0$ (left). In the real coefficient plane (right) the incidence line $b=0$ is smooth even at its tangency to the discriminant $4b=a^2$.}
\label{fig:inc}
\end{figure}

\section{A bounded lift of the Abel--Jacobi map}\label{sec:lift}

The translated Abel--Jacobi map
\[
 a\colon Y\longrightarrow\Jac C=\Pic^0(C),\qquad
 D\longmapsto [\cO_C(D)\otimes L^{-1}]
\]
has fiber $|L|$ over zero. The annihilator of the image of $da_D$ is $H^0(C,K_C(-D))$~\cite[\S3]{DS}, which vanishes since $m>2h-2$. Thus $a$ is a proper submersion with projective spaces as fibers. Over the universal cover of $\Jac C$ we can contract the base to zero and so move every divisor into $|L|$. To apply this deformation to $I$ we need a lift of $a\circ I$. Since $\M$ need not be compact, we must also control the lift along degenerating families.

Choose harmonic representatives $\alpha_1,\ldots,\alpha_{2h}$ of an integral basis of $H^1(C;\Z)$. They identify the underlying real torus of $\Jac C$ with $\R^{2h}/\Z^{2h}$. For $D_*\in|L|$, integration of these forms over a chain with boundary $D-D_*$ gives $a(D)$ modulo integral periods~\cite[\S3]{DS}.

\begin{proposition}\label[proposition]{prop:lift}
The map $a\circ I\colon\M\to\Jac C$ has a smooth bounded lift $v\colon\M\to\R^{2h}$. For every cycle $Z$ of class $A$ without component $C$ one can choose a lift $v(Z)$ of $a(I(Z))$ so that whenever $B^{(j)}\in\M$ converge stably with image cycle $Z$,
\[
        (I(B^{(j)}),v(B^{(j)}))\longrightarrow (I(Z),v(Z)).
\]
\end{proposition}

\begin{proof}
A small nonzero holomorphic section of $L$ has graph $B_*\subset U$. We take $D_*=I(B_*)$. The difference $Z-B_*$ bounds a three-chain in $X$. Its intersection with $C$ gives a chain from $D_*$ to $I(Z)$. We construct the relative class of this intersection directly, so that singular branches and tangencies enter with their multiplicities.

We use integral homology. Let $F_Z=\supp(I(Z)+D_*)$ and let $\Omega$ be a union of disjoint open disks in $C$, one about each point of $F_Z$. Both cycles lie in $W_\Omega=X\setminus(C\setminus\Omega)$. The hypothesis $b_1(X)=0$ gives $H_3(X)\simeq H^1(X)=0$. Hence the exact sequence
\[
 0\longrightarrow H_3(X,W_\Omega)\xrightarrow{\ \partial\ }
 H_2(W_\Omega)\longrightarrow H_2(X)
\]
determines a unique $b_\Omega$ with $\partial b_\Omega=[Z]-[B_*]$ in $H_2(W_\Omega)$.

Let $\pi\colon T\to C$ be an open normal disk bundle, $T^\times=T\setminus C$, and $\tau\in H^2(T,T^\times)$ its oriented Thom class. Excision, cap product and projection give
\begin{equation}\label{eq:thom}
\begin{aligned}
 H_3(X,W_\Omega)&\simeq H_3(T,T^\times\cup\pi^{-1}\Omega)\\
 &\xrightarrow{\ \frown\,\tau\ } H_1(T,\pi^{-1}\Omega)
       \xrightarrow{\ \pi_*\ } H_1(C,\Omega).
\end{aligned}
\end{equation}
The relative cap product applies since the two sets in the union are open. Its boundary formula has positive sign in degree two~\cite[\S3.3 and Theorem~4D.10]{Hat}. Thus the boundary in $H_0(\Omega)$ is obtained by mapping $[Z]-[B_*]$ under
\[
 H_2(W_\Omega)\longrightarrow H_2(W_\Omega,X\setminus C)
 \simeq H_2(\pi^{-1}\Omega,\pi^{-1}\Omega\setminus C)
\]
and capping with $\tau$ before projection. On each smooth domain this computes the local degrees in normal disks, exactly the vanishing orders counted by $I$ with the weights of the branches.

The inclusion $F_Z\subset\Omega$ induces an isomorphism $H_1(C,F_Z)\simeq H_1(C,\Omega)$. The image of $b_\Omega$ under~\eqref{eq:thom} therefore specifies a class
\[
 \gamma_Z\in H_1(C,F_Z),\qquad \partial\gamma_Z=I(Z)-D_* .
\]
By uniqueness of $b_\Omega$ and naturality, shrinking the disks leaves $\gamma_Z$ unchanged. Any two choices admit a common refinement. Since $F_Z$ is finite, the integrals
\begin{equation}\label{eq:periods}
                v(Z)=\left(\int_{\gamma_Z}\alpha_i\right)_{i=1}^{2h}
\end{equation}
depend only on the relative class and give a lift of $a(I(Z))$.

Suppose now that $B^{(j)}\in\M$ converge stably with cycle $Z$. If $C$ were a component of $Z$, it would exhaust the area and Hausdorff convergence would put $B^{(j)}$ inside $U$ for large $j$. This contradicts $B^{(j)}\cap V\ne\varnothing$. For fixed disks $\Omega$ we have $[B^{(j)}]=[Z]$ in $H_2(W_\Omega)$ for large $j$ by~\eqref{eq:localclass}. We may use smaller disks inside $\Omega$ to define $\gamma_{B^{(j)}}$. Naturality of~\eqref{eq:thom} then gives equality of the images of $\gamma_{B^{(j)}}$ and $\gamma_Z$ in $H_1(C,\Omega)$. Their boundaries show that each disk contains precisely as many points of $I(B^{(j)})$, counted with multiplicity, as the multiplicity of its center in $I(Z)$. We can take the disks arbitrarily small, so $I(B^{(j)})\to I(Z)$.

Short paths from the centers to the nearby points, repeated with multiplicity, give a chain $\delta_j$ in $\Omega$ with boundary $I(B^{(j)})-I(Z)$ (\Cref{fig:periods}). For any choice of chain representatives, $\gamma_{B^{(j)}}-\gamma_Z-\delta_j$ is an absolute cycle mapping to zero in $H_1(C,\Omega)$. The map $H_1(C)\to H_1(C,\Omega)$ is injective since $H_1(\Omega)=0$. Thus~\eqref{eq:periods} gives
\[
       v(B^{(j)})-v(Z)=\left(\int_{\delta_j}\alpha_i\right)_{i=1}^{2h}
                        \longrightarrow 0
\]
in $\R^{2h}$, with no ambiguity by an integral period.

Every sequence in $\M$ has a stably convergent subsequence, which proves boundedness. On $\M$ the same argument gives continuity, hence smoothness since $a\circ I$ is smooth and the covering is a local diffeomorphism.
\end{proof}

\begin{figure}[!htbp]
\centering
\includegraphics[width=.91\linewidth]{figures/periods.pdf}
\caption{In an annulus on $C$ two arcs of $\gamma_Z$ run from $d_1,d_2\in\supp D_*$ to a double point $p$ of $I(Z)$. When $p$ splits into $p_1,p_2$, the change is represented by the dashed arcs of $\delta_j$ in the disk $\Omega_p$ about $p$. Equality in $H_1(C,\Omega)$ rules out an extra turn around the annulus.}
\label{fig:periods}
\end{figure}

It remains to control the limiting divisors during the deformation into $|L|$.

\begin{lemma}\label[lemma]{lem:ends}
There are countably many smooth maps $f_j\colon T_j\to Y$ with $\dim_\R T_j\leq 2n-2$ and $f_j(T_j)\cap\Lambda=\varnothing$ such that every sequence in $\M$ without a convergent subsequence in $\M$ has a subsequence whose divisors converge to a point of some $f_j(T_j)$.
\end{lemma}

\begin{proof}
For a stable limit with cycle $Z$ the limiting divisor is $I(Z)$ by \Cref{prop:lift}. If a component lies in $\overline U$, the area argument of \Cref{lem:tube} identifies $Z$ with the graph of a nonzero holomorphic section. Scaling this section does not change its divisor. Thus even for graphs touching $\partial U$ the divisors lie in $|L|$, of complex dimension $n-1$ and disjoint from $\Lambda$.

Otherwise every $B_i$ meets $V$. A single multiplicity-one embedding would give smooth convergence in $\M$, since small normal graphs preserve the isotopy class. Thus $\sum_i\lambda_i\leq n-1$ by \Cref{lem:index}. For each choice of classes, genera and weights arising in these limits we take the product of the simple moduli spaces meeting $V$ and map $(B_1,\ldots,B_k)$ to $\sum_i r_i I(B_i)$. The fixed sphere contributes no parameters or intersections. By \Cref{lem:div} the map is smooth, with source of real dimension $2\sum_i\lambda_i$. On the whole product the $i$th simple image contains at most $\lambda_i$ prescribed points regardless of its multiplicity. Thus the image misses $\Lambda$. These maps and the inclusion of $|L|$ suffice.
\end{proof}

\Needspace{6\baselineskip}
\begin{proof}[Proof of \Cref{thm:isotopy}]
For $h\geq1$ we pull $a$ back to the universal cover of the Jacobian, obtaining
\[
 \widetilde Y=\{(D,u)\in Y\times\R^{2h}\mid a(D)=[u]\}.
\]
The map $\widetilde I=(I,v)\colon\M\to\widetilde Y$ has relatively compact image by \Cref{prop:lift}. Pulling the covering $\widetilde Y\to Y$ back by $f_j$ gives maps $\widetilde f_j\colon\widetilde T_j\to\widetilde Y$ with $\dim\widetilde T_j=\dim T_j$. By \Cref{lem:ends}, any sequence escaping compact subsets of $\M$ admits a subsequence whose lifted divisors converge into one of these images.

As a pullback of the proper submersion $a$, the map $\widetilde Y\to\R^{2h}$ is a smooth fiber bundle by Ehresmann's theorem. We trivialize it over the contractible base with fiber $|L|$ at zero. In the resulting coordinates $(u,D')\in\R^{2h}\times|L|$, sending $(u,D')$ to $((1-t)u,D')$ and projecting to $Y$ defines a homotopy
\[
 K\colon[0,1]\times\widetilde Y\longrightarrow Y,\quad
 K(0,D,u)=D,\qquad K(1,D,u)\in|L|.
\]
We perturb $K$ relative to the endpoints so that its compositions with $\widetilde I$ and all $\widetilde f_j$, with time included, are transverse to $\Lambda$ on $0<t<1$. As in \Cref{prop:parity}, postcomposition by flows of finitely many vector fields spanning $TY$ with times multiplied by $t(1-t)$ suffices. The maps on $[0,1]\times\widetilde T_j$ now miss $\Lambda$ in the interior by dimension, since $2n-1<\operatorname{codim}_\R\Lambda$. They miss it at the ends by \Cref{lem:ends} and~\eqref{eq:miss}.

For this perturbed homotopy the set
\[
       \{(t,B)\in[0,1]\times\M\mid K(t,\widetilde I(B))\in\Lambda\}
\]
is a compact one-manifold. Indeed, an escaping sequence would give an incidence on one of the excluded images by passage to a lifted limit. By \Cref{lem:div} and~\eqref{eq:miss} its boundary is exactly $\{0\}\times I^{-1}(\Lambda)$. The number of solutions in $\M$ is therefore even. Together with \Cref{lem:tube} this proves~\eqref{eq:parity}, already proved by intersection for $h=0$.

For any two representatives of $A$ in $\Xo$ we choose the data adapted to each in turn. By \Cref{prop:parity} the class with odd count is the same for both.
\end{proof}

\section{Rulings and simple ramification}\label{sec:ruling}

On the Hirzebruch surface $q\colon\F_e=\PP(\cO\oplus\cO(e))\to\Pone$, $e\geq0$, let $F$ be the fiber class and $H$ a section class with $H^2=e$. Thus $F^2=0$ and $H\cdot F=1$. For $e>0$ the negative section $\Sinfty$ represents $H-eF$, the exceptional class $E$ when $e=1$. A surface of degree $d$ over the base has class $dH+bF$.

\begin{lemma}\label[lemma]{lem:linear}
If $d\geq2$, $b\geq0$ and $(dH+bF)^2>0$, a general member of $|dH+bF|$ is smooth and irreducible and its projection has only simple ramification with distinct branch values. For $e>0$ and $b=0$ it is disjoint from $\Sinfty$.
\end{lemma}

\begin{proof}
The coefficients of the fiberwise homogeneous polynomial are sections on the base of degrees $b+ie$, $0\leq i\leq d$. These degrees are nonnegative, so the system is base point free and restricts to the complete system on every fiber. Its image has dimension two by the positive square. Bertini's theorem gives smoothness and irreducibility. On one fiber the condition of a triple root or two distinct double roots has codimension at least two, allowing the roots to vary. The zero polynomial has codimension $d+1$. Varying the fiber adds just one parameter. Finally $(dH+bF)\cdot\Sinfty=b$ when $e>0$.
\end{proof}

\Needspace{7\baselineskip}
\begin{proof}[Proof of \Cref{cor:ruled}]
Up to rescaling and symplectomorphism, a rational ruled symplectic surface has a standard K\"ahler model on $\F_0$ or $\F_1$~\cite[\S1]{AM}. We take the fiber area to be one, with $H$ of area at least one in the product and $E$ of positive area in $\F_1$. Write $A=dH+bF$ for the class of the given surface. For $d\leq1$ the result follows from~\cite[Theorem~B]{ST}.

Suppose $d\geq2$. In the product the genus is $(d-1)(b-1)$ by adjunction, so $b\geq1$. In $\F_1$ a compatible almost complex structure preserving the surface admits a holomorphic sphere in class $E-kF$ for some $k\geq0$~\cite[Proposition~2.2(iii)]{AM}. This sphere has degree one, so positivity of intersections gives $b-kd\geq0$. The only classes of square $-1$ in the orthogonal basis $H,E$ are $\pm E$, and area selects $E$. The product has even intersection form. Thus $A$ pairs nonnegatively with every exceptional class, and in both cases
\begin{equation}\label{eq:ruled}
 A^2=ed^2+2db>0,\qquad c_1\cdot A=(2+e)d+2b>4 .
\end{equation}
By \Cref{thm:isotopy} the surface is symplectically isotopic to a general member of the system in \Cref{lem:linear}.
\end{proof}

For the branch surface of a double cover we need to control the projection throughout the isotopy. Under a fixed ruling a symplectic surface can develop folds. Siebert and Tian vary the ruling so that its fibers and the surface are holomorphic for the same almost complex structure~\cite[Proposition~1.7]{ST}. Every critical point is then a tangency of complex lines. Here the two endpoint rulings are prescribed, and the contacts must remain quadratic with distinct images. We achieve this by varying the surface in the normal directions.

\begin{proposition}\label[proposition]{prop:relative}
Let $q\colon P\to S^2$ be an oriented sphere bundle with an integral symplectic form $\omega$ of fiber area one. Suppose $C_t$, $0\leq t\leq1$, is a symplectic isotopy of connected closed surfaces in class $A$ with $A\cdot F>0$ and $c_1(TP,\omega)\cdot A>4$. At each end suppose that an $\omega$-tame structure makes the surface and all fibers holomorphic, and the surface projects with simple ramification at distinct values. There are rulings $q_t$ and a symplectic isotopy $B_t$ with
\[
       q_0=q_1=q,\qquad B_0=C_0,\qquad B_1=C_1
\]
such that all critical points of $q_t|_{B_t}$ are simple and their values distinct. Here a simple critical point has zero differential and quadratic part equivalent to $z\mapsto z^2$ in oriented coordinates.

If a symplectic section $\Sinfty$ of $q$ is disjoint from all $C_t$ and holomorphic for both endpoint structures, it can be kept as a section of every $q_t$ disjoint from every $B_t$.
\end{proposition}

At a tangency the normal line of the surface maps isomorphically to the tangent plane of the base. Controlling the order of contact requires a second derivative of a normal variation at one point. Separating two critical values requires the values and first derivatives at both points. The latter interpolation accounts for the inequality $c_1\cdot A>4$.

\begin{lemma}\label[lemma]{lem:jets}
Let $D$ be a smooth real-linear Cauchy--Riemann operator on a complex line bundle $L$ of degree $m$ over a closed Riemann surface of genus $h$. At distinct points $z_i$ choose smooth local frames and real coordinates $(x_i,y_i)$. If the positive integers $a_i$ have sum $s$ and $m-s>2h-2$, the map
\[
 \ker D\longrightarrow\prod_i\C^{a_i},\qquad
 \xi\longmapsto\bigl(\partial_{x_i}^{\,j}\xi(z_i)\bigr)_{i,\,0\leq j<a_i}
\]
is onto.
\end{lemma}

\begin{proof}
Choose a holomorphic structure on $L$ and put $Z=\sum_i a_i z_i$. Conjugation by the inclusion $L(-Z)\to L$ off the marked points gives an operator $D_Z$. In holomorphic frames near a point of multiplicity $a$, with holomorphic coordinate $z$ centered there, the formulas are
\[
 D\xi=\bar\partial\xi+b\xi+c\bar\xi,\qquad
 D_Z u=\bar\partial u+bu+c\,\frac{\bar z^a}{z^a}\bar u .
\]
The last coefficient is bounded. The vanishing theorem for real-linear Cauchy--Riemann operators with $L^p$ lower order terms, $p>2$, applies to both operators~\cite[(1.5.4) and Lemma~1.5.2]{She}. They are surjective on $W^{1,p}$ with real kernel dimensions $2(m+1-h)$ and $2(m-s+1-h)$, respectively.

Multiplication by $z^a$ sends a solution of $D_Z$ to a weak solution of $D$, smooth by elliptic regularity and vanishing to order at least $a$. Conversely, the first nonzero homogeneous Taylor term of a solution of $D$ is holomorphic by the equation. A term of degree $j<a$ would have nonzero $j$th derivative in every nonzero real direction. Vanishing of the indicated jets therefore gives a Taylor polynomial through degree $a$ of the form $c_0z^a$, possibly zero. After division by $z^a$ the remainder is $O(|z|)$ with bounded first derivatives off zero. The quotient belongs to $W^{1,p}$ and solves $D_Zu=0$. Thus the kernel of the jet map is $\ker D_Z$, of real codimension $2s$ as required.
\end{proof}

\begin{proof}[Proof of \Cref{prop:relative}]
We first find a family of rulings by holomorphic spheres. We then vary the given surfaces through holomorphic curves for this family, keeping both ends fixed.

There is a path of tame structures $J_t$ with the given ends preserving $TC_t$ and, when present, $T\Sinfty$. Indeed, a compatible family preserving these planes is obtained by extending metrics from the symplectic splittings along the surfaces and taking polar decompositions. We may take the isotopy constant near the ends. There the tame structures admit fiberwise convex coordinates about the compatible choice~\cite[Proposition~2.25 and Exercise~2.26]{Wen}. Preservation of a complex subspace for the reference structure is a linear condition on the coordinate endomorphism, so straight segments attach the prescribed ends.

For an embedded holomorphic curve the normal linearization is a real-linear Cauchy--Riemann operator on its normal line, of degree the self-intersection. When this operator is onto, nearby images form a smooth moduli space with tangent space its kernel. In a smooth family of structures the corresponding parametrized space projects submersively to the parameter~\cite[Theorem~3 and Corollary~3.13]{WenN}, \cite[\S4.3]{Wen}.

Consider the $J_t$-holomorphic spheres in class $F$. We have $F^2=0$ and $c_1\cdot F=2$ by the endpoint fibers. Integrality and area one exclude splittings and multiple covers, and adjunction gives embeddedness. The normal operator is onto by~\cite[Lemma~1.5.2]{She}. Its kernel has real dimension two, and evaluation at one point is an isomorphism by \Cref{lem:jets}. Evaluation on the parametrized space of once-marked spheres, with time included, is therefore a local diffeomorphism to $[0,1]\times P$. It is proper by Gromov compactness, since a tree of constant spheres with only one mark and one attachment cannot be stable. Its image is open and closed. At $t=0$ positivity of intersections with the given fibers gives exactly one sphere through each point, so the covering has one sheet.

The unmarked family is a proper submersion onto the interval whose fibers are the spaces of leaves. A trivialization gives rulings $q_t$ with $q_0=q$. At the other end the leaves again coincide with the original fibers. Since $\operatorname{Diff}^+(S^2)$ is connected we can choose the trivialization with $q_1=q$. Each leaf meets $\Sinfty$, when present, transversely in one point by positivity and $F\cdot\Sinfty=1$.

We now fix the rulings. The genus $h$ and square $m$ of $C_t$ satisfy
\[
                    m-(2h-2)=c_1\cdot A>4.
\]
The normal operators along the family are onto. A fiberwise tubular chart along the section $t\mapsto C_t$ of the parametrized moduli space gives a smooth family $C_{t,a}$ of embedded $J_t$-holomorphic curves for $a$ near zero in $\R^{2(m+1-h)}$, with $C_{t,0}=C_t$. Here we have trivialized the vertical tangent bundle along the interval. We parametrize $C_{t,a}$ by graphs $u_{t,a}$ over $C_t$. At every nearby graph the $a$-variations project isomorphically to the kernel of its normal operator.

Write $G=q_t\circ u_{t,a}$ in local coordinates $(x,y)$ on the domain and a chart on the base. The complex structure $j$ induced on the domain and the quotient complex structure $J_Q$ on the base tangent plane induced by $dq_t$ satisfy $dG\circ j=J_Q\,dG$. In particular $G_x=0$ characterizes a critical point. The structure $J_Q$ may vary along a leaf, but all terms involving derivatives of $j$ or $J_Q$ vanish at a critical point. There we have
\[
                 d^2G(\eta,j\xi)=J_Q\,d^2G(\eta,\xi).
\]
By symmetry the Hessian is complex bilinear. Its nonzero values give the positive quadratic model, since the complex orientations agree with the given ones at the ends and vary continuously. The equations for a nonsimple critical point are therefore
\begin{equation}\label{eq:onejet}
                       G_x(z)=G_{xx}(z)=0 .
\end{equation}
For distinct critical points with the same value the equations, in separate domain charts, are
\begin{equation}\label{eq:twojets}
            G_x(z)=G_x(z')=0,\qquad G(z)=G(z'),\qquad z\ne z'.
\end{equation}

Both systems are submersive in $a$ at their zeros. Indeed, the graph coordinates lift a normal variation $\xi$ to the complement of the tangent plane given by the graph fibers. Applying $dq_t$ gives a variation of $G$ of the form $M(z)\xi(z)$. At a critical point the tangent plane of the graph is the leaf plane, so $M(z)$ is invertible. Differentiation in $x$ gives a triangular map on jets with this same invertible diagonal. By \Cref{lem:jets} we can prescribe the value and two derivatives at one point for~\eqref{eq:onejet}, with $s=3$, and values and first derivatives at two points for~\eqref{eq:twojets}, with $s=4$.

Set $a=t(1-t)b$ for a small constant vector $b$. In the interior of the interval, \eqref{eq:onejet} imposes four real equations on the three variables $(t,z)$ besides $b$, and~\eqref{eq:twojets} imposes six on the five variables $(t,z,z')$. By Sard's theorem both zero sets project to measure-zero subsets of the parameter ball, using countably many charts off the diagonal in the second case. Choosing $b$ outside these images gives $B_t=C_{t,t(1-t)b}$. For $b$ sufficiently small the family remains disjoint from $\Sinfty$ in the relative case. At a simple critical point the derivative of $G_x$ in the domain variables is invertible. The implicit function theorem and compactness now show that the critical points and their distinct values move smoothly over the interval.
\end{proof}

\section{Holomorphicity for distinct critical values}\label{sec:hol}

A branch surface in an oriented sphere bundle $q\colon P\to S^2$ has a positive simple tangency if in oriented bundle coordinates $(t,z)$ the ruling is $q(t,z)=t$ and the surface has equation $t=z^2$. We assume its projection preserves orientation away from the tangencies.

We first describe the symplectic forms used to compare two such branch surfaces. In the absence of a distinguished section we identify $P$ with $\F_e$ for $e=0$ or $1$. Given a section $\Sinfty$ of square $-e<0$, we identify the pair with $\F_e$ and its negative section~\cite[Lemma~2.4]{STcover}. Let $\omega_0$ be a K\"ahler form in the class dual to $H+F$ and $\sigma$ an area form of total area one on the base. We use
\begin{equation}\label{eq:forms}
                  \omega=\omega_0+kq^*\sigma
\end{equation}
with $k$ a large positive integer. This is an integral K\"ahler form of fiber area one.

For a smooth branch surface with positive simple tangencies at distinct values, we can make the surface and the fibers holomorphic for an almost complex structure tamed by~\eqref{eq:forms}. Choose positive complex structures on the base and on the vertical bundle standard in the tangency charts. The base charts may be taken disjoint. By~\cite[Lemma~1.5]{ST} the remaining choice is a section of an affine bundle modeled on the antilinear maps from base to vertical directions. We take the product structure in the charts. Elsewhere along the surface its tangent plane complements the vertical plane and determines the choice uniquely by invariance. The prescriptions agree on overlaps and extend over $P$. By~\cite[Proposition~1.2]{ST} a sufficiently large $k$ gives tameness, and we can use the same $k$ for both surfaces.

\Needspace{8\baselineskip}
\begin{proposition}\label[proposition]{prop:cover}
For $i=0,1$ let $\kappa_i\colon M_i\to P$ be double covers with smooth branch surfaces $B_i\sqcup\Sinfty$ of total fiber degree $r=2g+2$, $g\geq2$. Suppose $B_0,B_1$ are connected and homologous, and $\Sinfty$ is either empty or a common section of negative even square. If each branch surface projects with positive simple tangencies at distinct values and the maps $q\circ\kappa_i$ are positive Lefschetz fibrations, the two fibrations are isomorphic.
\end{proposition}

\begin{proof}
Let $A=[B_0]=[B_1]$. Without a fixed section the calculation~\eqref{eq:ruled} applies to the form~\eqref{eq:forms}, and $A$ pairs nonnegatively with every exceptional class. Indeed, the segment of K\"ahler forms joining it to the standard model of the same section and fiber areas gives an identification by Moser's theorem. With a fixed section, disjointness gives
\[
 A=(r-1)H,\qquad A^2=e(r-1)^2>0,\qquad
 c_1\cdot A=(e+2)(r-1)>4 .
\]
The intersection form is even in this case. Thus \Cref{thm:isotopy} gives a symplectic isotopy, disjoint from $\Sinfty$ when present. By \Cref{prop:relative} we may choose the isotopy $B_t$ and rulings $q_t$ with $q_0=q_1=q$ so that the critical points on $B_t\sqcup\Sinfty$ are simple and their values distinct throughout.

Let $\phi_t$ be an ambient isotopy starting at the identity, carrying $B_0$ to $B_t$ and fixing $\Sinfty$ pointwise. To compare monodromies we only need the regular fibers of
\[
                        p_t=q_t\circ\phi_t\circ\kappa_0.
\]
Over the complement of the moving critical values the map $(t,x)\mapsto(t,p_t(x))$ is a proper submersion. Along the ramification surface the tangent directions to that surface already project onto the base tangent space. A base isotopy identifies the moving values, so the regular bundles at the two ends have conjugate monodromies.

The covers $\phi_1\circ\kappa_0$ and $\kappa_1$ are topologically equivalent over $P$. Their characters agree on meridians of all components of $B_1\sqcup\Sinfty$, so the difference comes from $H^1(P;\field)=0$. The equivalence extends over the branch surface by the local double cover model. It identifies the monodromies in the mapping class group, since the topological and smooth mapping class groups of a surface agree. The classification of Lefschetz fibrations of genus at least two by their monodromy~\cite[Theorem~2.4]{Kas}, \cite[Theorem~1.1]{STcover} gives the isomorphism.
\end{proof}

\begin{proof}[Proof of \Cref{thm:hol}]
With no singular fibers the fibration is a product by~\cite[Theorem~1.1]{STcover}, and a fixed hyperelliptic curve gives the required model. Otherwise the double cover theorem of Siebert and Tian~\cite[Theorem~1.2 and Corollary~1.10]{STcover} gives
\[
             M\xrightarrow{\ \kappa\ }P\xrightarrow{\ q\ }S^2 .
\]
All singular fibers are irreducible, so no blowups are needed. The map $q$ is a sphere bundle and the smooth branch surface of $\kappa$ has even homology class, degree $r=2g+2$ over the base and positive simple tangencies at distinct values. Its components correspond to the orbits on the Weierstrass points.

If the action is transitive we take $P=\F_e$ with $e=0$ or $1$. The branch surface is symplectic for~\eqref{eq:forms}, so its class $rH+bF$ has $b\geq0$ and positive square by the proof of \Cref{cor:ruled}. We replace it by a general member of $|rH+bF|$.

Otherwise~\cite[Proposition~2.3]{STcover} identifies $P$ with $\F_e$ for some even $e>0$ and the branch surface with $\Sinfty$ and a connected component in class $(r-1)H$. The alternative consisting entirely of disjoint sections would have no critical values. We keep $\Sinfty$ and replace the other component by a general member of $|(r-1)H|$.

By \Cref{lem:linear} each replacement is smooth and connected with simple ramification at distinct values and is disjoint from the fixed section when present. Since $\Pic(\F_e)=\Z H\oplus\Z F$, the even total class gives a square root of the divisor line bundle. The corresponding holomorphic double cover is smooth. At a tangency its projection has local form $(v,z)\mapsto v^2+z^2$. By \Cref{prop:cover} the resulting fibration is isomorphic to $p$.
\end{proof}

\Needspace{10\baselineskip}
\section{Fibrations with two nodes in a fiber}\label{sec:twist}

We construct the fibrations of \Cref{thm:pair}. In the holomorphic example an involution of the ruling sphere interchanges the branch points in pairs. Cutting the sphere bundle along a circle in the base and regluing by a full twist preserves the branched covering of the base by the branch curve. The twist joins points from different pairs. We will see its effect on two vanishing circles in the integral homology of a fiber.

\subsection{The branch curve}

Fix $g\geq2$ and put $r=2g+2$. Consider the degree-$r$ map
\begin{equation}\label{eq:rational}
 f\colon\Pone_z\longrightarrow\Pone_\zeta,\qquad
 f(z)=R(z^2),\qquad R(u)=u\,\frac{u^g-1}{u^g+1}.
\end{equation}
It has one simple ramification point over each of $0,\infty$ and two over each of $2g$ further values. Indeed the numerator of $R'$ in the variable $X=u^g$ is $X^2+2gX-1$, with roots $a=\sqrt{g^2+1}-g$ and $-1/a$. The poles of $R$ are simple, including the pole at infinity. Each root gives $g$ distinct critical values by rotation, of modulus less than one for $a$ and greater than one for $-1/a$. The substitution $u=z^2$ doubles the ramification points over these values and adds the two over $0,\infty$.

On $[0,1]$ the function $R$ decreases to $R(a^{1/g})$ and then increases to zero. Choose $\zeta_0\in(R(a^{1/g}),0)$. The set $S=f^{-1}(\zeta_0)$ contains four real points $-y,-x,x,y$ with $0<x<y<1$. The intervals
\begin{equation}\label{eq:arcs}
                 \alpha=[-x,x],\qquad \beta=[x,y]
\end{equation}
have interiors disjoint from $S$. Along the real segment from $\zeta_0$ to zero the two points $\pm x$ approach zero while $\pm y$ approach $\pm1$, so $\alpha$ is a vanishing arc.

Take a small closed disk $\Delta$ of regular values tangent at $\zeta_0$ to the vertical line through $\zeta_0$ and lying to its left. Let $\chi\colon\Pone_t\to\Pone_\zeta$ be a double cover branched at two distinct interior points of $\Delta$. The curve
\begin{equation}\label{eq:pullback}
          B_0=\{(t,z)\in\Pone_t\times\Pone_z\mid\chi(t)=f(z)\}
\end{equation}
is smooth since $\chi$ and $f$ have disjoint branch values. Projection to $z$ is a double cover branched at the $2r$ preimages under $f$ of the two branch values of $\chi$. Thus $B_0$ is connected of genus $r-1$. Its projection to $t$ has four values with one ramification point and $4g$ values with two. With the first factor as base we have $[B_0]=rH+2F$.

\subsection{Regluing the sphere bundle}

The double cover $\chi^{-1}(\Delta)$ of the disk with two simple branch points is an annulus. Its complementary closed disks $D_1,D_2$ each map isomorphically to $\Pone_\zeta\setminus\operatorname{int}\Delta$. Write $t_i\in\partial D_i$ for the points over $\zeta_0$ (\Cref{fig:twist}). Over a slightly larger disk of regular values the pair $(\Pone_z,f^{-1}(\zeta))$ admits a trivialization by isotopy extension, equal to the identity at $\zeta_0$. Pullback gives a marked trivialization over the annulus and collars of its boundary.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.93\linewidth]{figures/gluing.pdf}
\caption{The two lifts of the segment from $\zeta_0$ to zero start at $t_1,t_2$ on opposite sides of the annulus (left). Crossing $\partial D_2$ changes the vanishing arc by a full twist about $\beta$ (right). The winding portion of $\psi(\alpha)$ replaces the dashed segment of $\alpha$.}
\label{fig:twist}
\end{figure}

We cut the sphere bundle over $\partial D_2$ and reglue it in this trivialization by
\begin{equation}\label{eq:twist}
                     \psi=\tau_\beta^2 ,
\end{equation}
where $\tau_\beta$ is a positive half twist supported in a disk about $\beta$ containing only $x,y$ of the marked points. Since $\psi$ fixes $S$ pointwise, the marked sections are still constant in the collar. The new branch surface $B_\psi$ is smooth and its projection is identified with the original branched covering $B_0\to\Pone_t$. Thus its permutation monodromy is transitive and commutes with the involution induced by~\eqref{eq:rational},
\begin{equation}\label{eq:rho}
                 \rho\colon S\longrightarrow S,\qquad z\longmapsto-z .
\end{equation}

In product coordinates the clutching loop is the conjugate of the constant $\psi$ by a loop of trivializations extending over $\Delta$. It is null homotopic, so the sphere bundle is again trivial. In a product identification $B_\psi$ is symplectic for the sum of a fiber area form and a sufficiently large base area form. Its tangent plane at each tangency is the positive vertical plane and the projection elsewhere preserves orientation. Writing $[B_\psi]=rH+bF$, adjunction gives $r-1=(r-1)(b-1)$. Hence
\begin{equation}\label{eq:bclass}
                       [B_\psi]=[B_0]=rH+2F .
\end{equation}

\subsection{Vanishing circles}

The even class~\eqref{eq:bclass} gives a holomorphic double cover along $B_0$ and a smooth double cover along $B_\psi$. In the smooth case we use the line bundle construction of~\cite[construction preceding Proposition~4.4]{STcover}. At the tangencies we take $t-z^2$ as the local defining section in disjoint centered bundle charts. These choices of normal coordinates can be made on disjoint disks of the branch surface.

For both covers the projection to $t$ has local equation $t=\xi^2+z^2$ at every tangency and is submersive elsewhere. Denote the resulting fibrations by $p_0,p_\psi$. Their regular fibers are double covers of the sphere branched at $r$ points and have genus $g$. Parallel transport can be chosen equivariant for the deck involution, so the monodromy is hyperelliptic. In a fiber with $j=1$ or $2$ nodes the normalization is a double cover of the sphere branched at $r-2j\geq2$ points, hence connected.

We can separate the critical values by arbitrarily small perturbations on the same total spaces. Near one tangency in each two-node fiber, translate the base coordinate by a small constant, with a cutoff supported in the branch chart and equal to one on a smaller chart. For small translations this gives an ambient diffeomorphism of the ruled surface. On the compact transition region the branch projection remains submersive. Composing each cover with the corresponding diffeomorphism preserves~\eqref{eq:bclass} and gives positive simple tangencies at distinct values. By \Cref{prop:cover} the perturbed fibrations are isomorphic. In particular their total spaces are orientation-preservingly diffeomorphic, so $p_0$ and $p_\psi$ can be taken on the same four-manifold $M$.

We return to $p_\psi$ with its original critical values. Mark the sphere over $t_1$ by $S$. The lifts of the arcs~\eqref{eq:arcs} to the regular fiber are circles meeting transversely in one point over $x$. Denote their oriented integral homology classes by $v,w$, so $v\cdot w=\pm1$. The first path of \Cref{fig:twist} starts at $t_1$ and follows the lift of the segment to zero in $D_1$. For the second we cross the annulus to $t_2$ and then follow the lift in $D_2$. Before regluing, the marked trivialization identifies the two vanishing arcs. A half twist about $\beta$ lifts, up to the deck transformation, to a Dehn twist about the lift of $\beta$~\cite[\S1]{STcover}. By~\eqref{eq:twist}, crossing the seam acts on $v$ by the square of the transvection along $w$ or its inverse, up to sign. We can therefore orient the vanishing circles of these two one-node fibers so that their classes satisfy
\begin{equation}\label{eq:two}
              v,\qquad v'=v\pm2w,\qquad |v\cdot v'|=2 .
\end{equation}
The two classes coincide modulo two. Their integral difference determines $w$ up to sign, as seen in \Cref{fig:torus}.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.85\linewidth]{figures/torus.pdf}
\caption{The double cover of a disk about $\alpha\cup\beta$ with just three branch points $-x,x,y$. Identifying opposite sides and removing the shaded disk gives a torus with one boundary component. The lifts $v,w$ meet over $x$ (left). The full twist gives $v'=v+2w$ with the orientations shown, and the two crossings with $v$ have the same sign (right).}
\label{fig:torus}
\end{figure}

\section{The obstruction to holomorphicity}\label{sec:obstruction}

On $B_0$ the permutation $\rho$ of~\eqref{eq:rho} is induced by $(t,z)\mapsto(t,-z)$. For $B_\psi$ it still commutes with permutation monodromy. We will show that in a holomorphic model it would have to lift to an automorphism of the fibration. To see why, we first determine the branch curve of such a model, and then recover its marked points from the individual vanishing circles.

\begin{lemma}\label[lemma]{lem:adjoint}
If $p_\psi$ is isomorphic to a holomorphic fibration $p'\colon M'\to\Pone$, there is a holomorphic map $q'\colon M'\to\Pone$ such that
\[
                  (p',q')\colon M'\longrightarrow\Pone\times\Pone
\]
is a finite flat double cover. Its branch curve $B'$ is smooth and connected of class $rH+2F$ with the first factor as base. Its genus is $r-1$ and its second projection has degree two.
\end{lemma}

\begin{proof}
The holomorphic double cover branched along $B_0$ in~\eqref{eq:pullback} is a rational surface of Picard number $4g+6$ by the converse in Kitagawa's description of these fibrations~\cite[Corollary~2.4]{Kit}. Separating the critical values in \Cref{sec:twist} showed that $M'$ is diffeomorphic to this surface. Rationality is invariant under diffeomorphism of complex surfaces~\cite[Theorem~4.1]{OT}, so $M'$ is rational. On a smooth rational surface the Picard number equals the second Betti number, so the Picard number of $M'$ is also $4g+6$.

At a critical point of $p'$ the real second differential is equivalent to that of $(z,w)\mapsto zw$ under real linear changes of coordinates. It has zero radical, so the holomorphic Hessian is nonsingular and the critical point is a node by the holomorphic Morse lemma. Every fiber is reduced since $p'$ is submersive away from finitely many points, and irreducible since its normalization is connected. Thus $p'$ is relatively minimal. Kitagawa's theorem gives a $(-1)$-section and a ruling $q'$ for which $(p',q')$ is a generically finite double cover with branch divisor of class $rH+2F$~\cite[Theorem~2.2 and Corollary~2.4]{Kit}.

Any contracted curve would be a whole fiber of $p'$. The degree of $q'$ on a fiber is two by intersection with a general fiber of $q'$, so there are no such curves. The product map is proper and quasi-finite, hence finite. It is flat by miracle flatness since source and target are smooth of the same dimension. Trace splitting gives an equation $\xi^2=s$ with $s$ a section of the square of a line bundle. Smoothness of $M'$ implies smoothness of $B'=\{s=0\}$. At a tangency to the ruling the equation takes the form $\xi^2=t-\varphi(z)$ after rescaling $\xi$ by a unit. Nondegeneracy of the Hessian gives simple ramification of $\varphi$.

The components of $B'$ have nonnegative bidegrees and are disjoint. Since both total degrees are positive, two or more components would give a pair with positive intersection. Thus $B'$ is connected. Adjunction gives genus $r-1$, and $B'\cdot H=2$ gives the degree of its second projection.
\end{proof}

An isomorphism of fibrations need not specify any correspondence between the marked spheres of two double cover descriptions. We recover this correspondence using homology modulo two. For a set $S$ of $r=2g+2$ elements put
\[
 W(S)=\left\{\epsilon\in\field^S\ \middle|\ \sum_{s\in S}\epsilon_s=0\right\}
                 \big/\langle\mathbf1\rangle,\qquad
 \eta_{i,j}=[e_i+e_j]\quad(i\ne j),
\]
where $e_i$ denotes the coordinate vector at $i$. The dot product induces a symplectic pairing on $W(S)$.

For a double cover of the sphere branched at $S$ we use the natural identification
\begin{equation}\label{eq:modtwo}
                    H_1(\Sigma_g;\field)\simeq W(S).
\end{equation}
Indeed, for a disk containing all the marked points, Arnol'd's description of the homology of its double cover gives the even subspace of $\field^S$ by projection of cycles off the ramification points~\cite[\S2.2]{BM}. Capping the two boundary circles kills their common class $\mathbf1$. The lift of an arc joining $i$ and $j$ represents $\eta_{i,j}$, since it is parallel to a boundary circle over a disk about the arc. Interior crossings of two arcs lift in pairs, and a common endpoint contributes one modulo two. Thus~\eqref{eq:modtwo} respects the pairing, as the classes $\eta_{i,j}$ span.

\begin{lemma}\label[lemma]{lem:pairs}
Let $|S|=|S'|=r\geq6$. Suppose an isometry $W(S)\to W(S')$ takes $\eta_{i,j}$ to a class $\eta_{i',j'}$ for every edge $\{i,j\}$ of a connected graph on $S$. Then it is induced by a unique bijection $S\to S'$.
\end{lemma}

\begin{proof}
Two classes of this form have pairing one precisely when their pairs share a single endpoint. Their sum is then the class of the other two endpoints. Along a simple path in the graph we can add successive edge classes, with pairing one at each step, so the isometry takes the class of every pair to the class of a pair.

Distinct pairs give distinct classes since $r\geq6$. A family of at least four distinct pairwise intersecting pairs has a common vertex, since otherwise it lies in a triangle. Thus the $r-1$ pairs at each vertex go to the $r-1$ pairs at a vertex of $S'$. Two such stars intersect in a single pair, proving both assertions.
\end{proof}

\begin{proof}[Proof of \Cref{thm:pair}]
It remains to rule out a holomorphic model of $p_\psi$. Suppose one exists and use the double cover of \Cref{lem:adjoint}. Identify the bases by the given isomorphism of fibrations and denote by $S'$ the branch set of the covering of the ruling sphere over $t_1$ in this model.

Choose paths from $t_1$ to the critical values whose meridians generate the fundamental group of the punctured base. Each node of $p_\psi$ gives a vanishing arc transported to the marked sphere. The endpoint pairs form a connected graph on $S$. Indeed each meridian acts by the product of the transpositions for its nodes and hence preserves every component of this graph, while the action is transitive.

The isomorphism preserves the individual vanishing circles along these paths, including those in a two-node fiber. As one circle shrinks to a node its image lies eventually in the local annulus at the corresponding node. Its class modulo two is nonzero by~\eqref{eq:modtwo}, so it is essential in the annulus and represents the core up to sign. Transport back along the path gives the assertion. The induced isometry $W(S)\to W(S')$ therefore satisfies \Cref{lem:pairs}. The resulting bijection intertwines the permutation monodromies by naturality of~\eqref{eq:modtwo} and faithfulness of the action on the classes $\eta_{i,j}$.

It follows that $\rho$ induces a permutation of $S'$ commuting with the monodromy of $B'\to\Pone$. This permutation defines a deck transformation $\delta$ over the regular values. It is holomorphic by local inversion and extends over the branch values by the local power maps, since it identifies cycles of equal length. The second projection $B'\to\Pone$ has degree two and $B'$ has genus $r-1\geq2$. The canonical map of $B'$ is this projection followed by an embedding~\cite[Theorem~2.8.7(i)]{Poo}. Since $\delta$ acts on the canonical image, it descends under the second projection to a M\"obius transformation $\mu$. Thus $\delta$ is the restriction of the product automorphism
\[
                            (t,z)\longmapsto(t,\mu(z)).
\]
This automorphism acts trivially on the Picard group and preserves the line bundle of the double cover. The section defining $B'$ changes by a nonzero constant, absorbed by rescaling the square-root coordinate. Hence the automorphism lifts to $M'$ over the base.

Transport the action of the lift to $H_1(\Sigma_g;\Z)$ for the marked regular fiber of $p_\psi$, and call it $T$. It preserves the intersection form and commutes with every monodromy operator since the lift acts over the identity on the base. In particular it commutes with the two transvections along $v,v'$ in~\eqref{eq:two}. For a primitive class the image of its transvection minus the identity is the cyclic group generated by that class. Consequently
\[
               Tv=\epsilon_1 v,\qquad Tv'=\epsilon_2 v',
               \qquad \epsilon_1,\epsilon_2\in\{1,-1\}.
\]
Since $v\cdot v'\ne0$, preservation of the pairing gives $\epsilon_1=\epsilon_2$. The equality $v'-v=\pm2w$ and torsion freeness now give $Tw=\epsilon_1w$.

Modulo two, $T$ must therefore fix $\eta_{x,y}$, the class of the lift of $\beta$. Its action is induced by $\rho$, which sends $\eta_{x,y}$ to $\eta_{-x,-y}$. These classes are distinct for $r\geq6$, a contradiction.
\end{proof}

\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The author takes full responsibility for the content.

\begingroup
\small
\bibliographystyle{alpha}
\bibliography{symplectic_isotopy}
\endgroup

\end{document}